\documentclass[11pt,reqno,a4paper]{amsart}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb}
\usepackage[textwidth=6.12in,textheight=8.65in,centering]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Jacobsthal's function and domination in unitary Cayley graphs},
  pdfauthor={Wren Aquila},pdfsubject={Graph domination and elementary number theory}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\eps}{\varepsilon}
\newcommand{\gt}{\gamma_{\mathrm t}}
\title[Jacobsthal's function and graph domination]{Jacobsthal's function and domination\\in unitary Cayley graphs}
\author{Wren Aquila}
\date{8 December 2026}

\begin{document}
\begin{abstract}
For every pair of positive integers $j,T$ there is an integer $n$ with at
least $T$ distinct prime factors for which Jacobsthal's function exceeds
the total domination number of the unitary Cayley graph by at least $j$.
This proves a conjecture of Vemuri. Every sufficiently large primorial
works, and along the primorials the ratio of the two quantities tends to
infinity. We prove that both the ordinary and the total domination numbers
are asymptotic to $\omega(n)n/\varphi(n)$, uniformly as $\omega(n)\to\infty$.
More generally, the least length of a simple cycle giving each vertex
at least $r$ distinct neighbours on the cycle is asymptotic to
$(\omega(n)+r)n/\varphi(n)$ throughout $1\le r\le\varphi(n)$.
\end{abstract}
\maketitle

\section{The gap on primorials}\label{sec:intro}

For an integer $n\ge2$, let $X_n$ be the graph on $\Z/n\Z$ in which $u$ and $v$ are adjacent
when $\gcd(u-v,n)=1$. The neighbourhood of a vertex $b$ is the translate
$b+(\Z/n\Z)^\times$ of the units. A dominating set contains a neighbour of each
vertex outside the set. A total dominating set contains a neighbour of
every vertex, including its own members. Write $\gamma(X_n)$ and
$\gt(X_n)$ for their respective minimum sizes. Jacobsthal's function
$g(n)$ is the least $k$ for which every $k$ consecutive integers contain
an integer coprime to $n$. Any $g(n)$ consecutive residues form a total
dominating set, since their differences from a given vertex are
consecutive. Thus $\gamma(X_n)\le\gt(X_n)\le g(n)$.

In 2019 Vemuri conjectured that, for every $j\ge1$, a gap of at least $j$
occurs at moduli with arbitrarily many distinct prime factors
\cite[Conjecture~1.11]{vemuri}. Write $\omega(n)$
for their number, $\varphi$ for Euler's totient, $\pi(y)$ for the number
of primes up to $y$, and $P(y)$ for their product. Write $\gamma_{\rm E}$
for Euler's constant. The results below are unconditional.

\begin{theorem}\label{thm:gap}
For every pair of positive integers $j,T$, there exists an integer $n$
such that $\omega(n)\ge T$ and $\gt(X_n)\le g(n)-j$. In fact every
$n=P(y)$ with $y$ sufficiently large in terms of $j,T$ satisfies both
inequalities. As $y\to\infty$,
\begin{equation}\label{eq:primorial}
 \gamma(X_{P(y)})\sim\gt(X_{P(y)})\sim e^{\gamma_{\rm E}}y,
 \qquad \frac{g(P(y))}{\gt(X_{P(y)})}\longrightarrow\infty .
\end{equation}
In particular $g(n)-\gamma(X_n)$ is unbounded, answering the question
of Defant and Iyer.
\end{theorem}

If $n$ is the product of $t$ distinct primes greater than $t+1$, each
prime divides at most one member of a block of length $t+1$, so
$g(n)\le t+1$. Given any $t$ proposed vertices, the Chinese remainder
theorem supplies a target agreeing with each vertex at its own assigned
prime. Hence $\gt(X_n)=g(n)=t+1$.

Let $m_r(n)$ be the least size of a set containing at least $r$ distinct
neighbours of every vertex, and $c_r(n)$ the least length of a simple
cycle with this property. All graph edges count, including chords. For $n\ge3$ the natural
cyclic order of the residues attains multiplicity $\varphi(n)$.
Thus $m_1(n)=\gt(X_n)$ and $c_1(n)$ is the length of a shortest dominating cycle.

\begin{theorem}\label{thm:uniform}
Put $t=\omega(n)$, $\kappa=n/\varphi(n)$ and
$\eps=(\log\log t/\log t)^{1/2}$. Uniformly over all $n$ as $t\to\infty$,
\[
 \gamma(X_n)=(1+O(\eps))t\kappa,\qquad
 \gt(X_n)=(1+O(\eps))t\kappa .
\]
For all integers $1\le r\le\varphi(n)$, uniformly in $n$ and $r$,
\begin{equation}\label{eq:multiple}
 m_r(n)=(1+O(\eps))(t+r)\kappa,\qquad
 c_r(n)=(1+O(\eps))(t+r)\kappa .
\end{equation}
All implied constants are absolute. The prime powers dividing $n$ are unrestricted.
\end{theorem}

Defant and Iyer constructed moduli with unbounded $\omega(n)$ satisfying
$\gt(X_n)\le g(n)-1$ and asked whether $g(n)-\gamma(X_n)$ could grow
arbitrarily large \cite[Theorem~3.4 and the question following it]{defant}.
Burcroff constructed dominating cycles of length at most $g(n)-2$ with
unbounded $\omega(n)$, and asked for a single example with
$\gt(X_n)\le g(n)-3$ \cite[Theorem~3.1 and Corollary~3.2]{burcroff}.
Vemuri proved that any one example of a fixed total-domination gap gives
examples with arbitrarily many distinct prime factors. He obtained a
gap of at least $16$ in this sense \cite[Theorems~1.9 and~1.10]{vemuri}.

The numerical distinction used there concerns two values of Jacobsthal's
function. Let $H(k)=\max_{\omega(n)=k}g(n)$ and let $h(k)$ denote $g$
at the product of the first $k$ primes. Hajdu and Saradha proved
$H(k)=h(k)$ for $1\le k\le23$ and $H(24)=236>234=h(24)$
\cite[Theorem~1.2]{hajdu}. Ziller computed $H(k)$ through $k=43$.
The values $H(41)=566$ and $h(41)=550$ give Vemuri's numerical input
\cite[Table~2]{ziller}. Vemuri's Conjecture~4.7 predicts that
$g(\prod_i p_i)-g(\prod_i q_i)$ can be arbitrarily large for two
increasing $k$-tuples of primes with $q_i\le p_i$ for every $i$.
Theorem~\ref{thm:gap} compares the graph and Jacobsthal's function
at a single modulus.

For squarefree $n$, Vemuri already gave the lower bound
$\gamma(X_n)\ge(1-o(1))t\kappa$, and at the product of the first $t$
primes he obtained $t\log t\ll\gamma(X_n)\ll t(\log t)^2$
\cite[Corollaries~2.2 and~2.4]{vemuri}. The projection onto the radical
observed by Defant and Iyer extends the lower bound to general $n$
\cite[\S3]{defant}.
Stumpf studied coverings by translates of the reduced residues.
For a subset of positive density $\alpha$ in a finite additive group of order
$m$, his greedy bound is
$\lfloor(\log m)/\alpha\rfloor+1$ translates. His application to the
primorial gives $O(t(\log t)^2)$ translates. He also proved that the
next consecutive translate minimizes the sum of its pairwise overlaps
with an initial run of consecutive translates
\cite[Theorems~2.8, 3.9 and pp.~29--30]{stumpf}.
Our upper bound uses that the residue alphabets have distinct prime sizes.
We give several prospective vertices the same label on the large primes.
After the small-prime coordinates are chosen, we count each surviving
label once. This limits how many of them a target can eliminate on the
remaining coordinates.

\section{Counting surviving labels}\label{sec:labels}

Write $L=\log t$ and $\eps=\sqrt{(\log L)/L}$. In this section we
prove the ordinary and total domination estimates, together with the
estimate for $m_r$ in the range $1\le r\le tL^9$. All bounds are for
sufficiently large $t$ and are uniform throughout this range. By the
Chinese remainder theorem (CRT), each vector of residues modulo the
distinct primes dividing $n$ has exactly $n/\rad(n)$ lifts in $\Z/n\Z$,
where $\rad(n)=\prod_{p\mid n}p$. Two lifts are adjacent precisely when
their vectors differ in every coordinate.

Put $S=t+r$ and define
\[
 z=t/L^5,\qquad A=\lceil S/\eps\rceil,\qquad
 R=\prod_{\substack{p\mid n\\p\le z}}p,\qquad \kappa_s=R/\varphi(R).
\]
An empty product is one. The estimates we need are
\begin{equation}\label{eq:small}
 \sum_{z<p<A}\frac1p\ll\eps^2,\qquad
 \kappa=(1+O(\eps))\kappa_s,\qquad
 \kappa_s\ll L,\qquad \log R\ll z .
\end{equation}
Indeed $\log z=L-5\log L$ and $\log A=L+O(\log L)$. Mertens'
product estimate
$\prod_{p\le u}(1-1/p)^{-1}=e^{\gamma_{\rm E}}\log u+O(1)$
bounds the first sum by the logarithm of the ratio of the two endpoint
products, up to the harmless endpoint terms. Of the primes dividing $n$,
at most $t$ are at least $A$, and their reciprocal sum is at most
$t/A\le\eps$. This proves the second estimate. Mertens' estimate and
the prime number theorem give the last two
\cite[Theorems~3.4(c) and~8.1]{kouk}.

\subsection{The lower bounds}
Suppose a list of $s\le(1-2\eps)S\kappa_s$ vertices is proposed for
$r$-fold total domination. Choose a target residue uniformly at each
$p\mid R$, independently. Any listed vertex differs from the target
on all these coordinates with probability $1/\kappa_s$. Some small
target therefore leaves at most $s/\kappa_s$ candidates, counted
with multiplicity. There are at least $t-\pi(z)$ further coordinates.
On each of them one can eliminate a candidate by making the target
agree with it. Since $\pi(z)+1=o(S\eps)$, one can leave at most $r-1$
candidates. CRT supplies a target with these digits. By \eqref{eq:small},
\begin{equation}\label{eq:lower}
 m_r(n)\ge (1-O(\eps))S\kappa .
\end{equation}

For ordinary domination start with $s\le(1-2\eps)t\kappa_s$.
The same procedure eliminates every candidate and leaves at least
$t\eps$ free coordinates. Varying those digits gives at least
$2^{\lfloor t\eps\rfloor}>s$ possible target vectors, since
$s=O(tL)$. At least one is absent from the projection of the list.
Any lift of it is an exterior vertex with no neighbour on the list.
This proves $\gamma(X_n)\ge(1-O(\eps))t\kappa$.

\subsection{The upper bound}
Take $k=\lceil(1+C\eps)S\kappa_s\rceil$ slots, with $C$ an absolute
constant to be chosen. Label them by repeating $0,1,\ldots,A-1$ in
this order. In a slot of label $a$, take the digit $a\bmod p$ at
every prime $p\mid n$ greater than $z$. At every prime $p\mid R$
draw the digit uniformly and independently, with fresh draws in each
slot.

Fix a small target vector modulo $R$. Call a slot surviving if it
differs from that target at each $p\mid R$, and let $U$ count the
labels with at least one surviving slot. If $d_a$ is the number of
slots with label $a$, two terms of inclusion--exclusion give
\begin{equation}\label{eq:mean}
 \frac{k}{\kappa_s}-\frac{k^2}{2A\kappa_s^2}
 \ \le\ \sum_a\left(\frac{d_a}{\kappa_s}
           -\frac{\binom{d_a}{2}}{\kappa_s^2}\right)
 \ \le\ \E U\ \le\ \frac{k}{\kappa_s}.
\end{equation}
Indeed $d_a-1\le k/A$ for every occupied label. At a prime $p>z$ a
single target digit agrees with at most $\lceil A/p\rceil$ labels.
No choice of all the remaining digits can eliminate more than
\begin{equation}\label{eq:loss}
 B=\sum_{\substack{p\mid n\\p>z}}\lceil A/p\rceil
 \le t+A\sum_{z<p<A}\frac1p\le t+O(S\eps)
\end{equation}
surviving labels. Both the subtraction in \eqref{eq:mean} and the
excess over $t$ in \eqref{eq:loss} are $O(S\eps)$ with absolute
constants independent of $C$, once $t$ is large enough that
$C\eps\le1$. We can therefore fix $C$ such that
$\E U\ge r+B+2S\eps$.

The indicators of survival for distinct labels are independent. Their
sum has mean $O(S)$, so the Chernoff lower-tail inequality gives
$\Prb(U<r+B)\le\exp(-cS\eps^2)$ for an absolute $c>0$.
There are $R$ small target vectors and $\log R=O(z)=o(S\eps^2)$.
With probability tending to one, at least $r$ labels survive every
full target. Distinct labels give distinct residue vectors, since the
product of the primes in the remaining coordinates is at least
$2^{t-\pi(z)}>A$. Taking one lift per distinct vector thus retains
$r$ distinct neighbours of each target, even after duplicate slots
are discarded. This gives $m_r(n)\le k\le(1+O(\eps))S\kappa$.
Together with \eqref{eq:lower} and $\gamma\le\gt=m_1$, this proves
both ordinary and total domination estimates in Theorem~\ref{thm:uniform}.

\begin{proof}[Proof of Theorem~\ref{thm:gap}]
At $n=P(y)$, the prime number theorem gives $t=\pi(y)\sim y/\log y$,
and Mertens' estimate gives $\kappa\sim e^{\gamma_{\rm E}}\log y$.
The estimates just proved give the first part of \eqref{eq:primorial}.
For an integer $x\ge2$, let $Y(x)$ be the largest $h$ such that one residue
class modulo each prime $p\le x$ suffices to cover $1,\ldots,h$.
If the classes are $a_p\bmod p$, choose $d\equiv-a_p\bmod p$ for each
$p$ by CRT. Then every $d+i$, $1\le i\le h$, has a prime divisor at
most $x$. Conversely a run beginning at $d+1$ supplies the classes
$-d\bmod p$. Hence $Y(x)=g(P(x))-1$.
Ford, Green, Konyagin, Maynard and Tao proved the bound
\begin{equation}\label{eq:fgkmt}
 Y(x)\gg x\log x\,\frac{\log_3 x}{\log_2 x}
\end{equation}
for all sufficiently large $x$, where $\log_i$ is the $i$-fold iterated
logarithm \cite[(1.1)--(1.2), pp.~67--68]{fgkmt}. Taking $x=\lfloor y\rfloor$
shows $g(P(y))/y\to\infty$. Thus the ratio in \eqref{eq:primorial}
tends to infinity and the difference tends to infinity as well.
For given $j,T$, take $y$ large enough that the difference is at least
$j$ and that $\pi(y)\ge T$. The same primorials give the ordinary
domination conclusion since $\gamma\le\gt$.
\end{proof}

\section{A cycle through the selected vertices}\label{sec:cycle}

Continue to assume $1\le r\le tL^9$. We keep the labels, $A$ and $k$
from Section~\ref{sec:labels}, and modify how the small digits are drawn.
Divide each run of labels $0,\ldots,A-1$, including the final partial
run, into consecutive blocks of $b=\lceil1/\eps\rceil$ slots, with a
possibly shorter last block per run. There are at most
$k/b+\lceil k/A\rceil=O(\eps k+1)$ blocks.

At each $p\mid R$ start a block with a uniform digit. At each later slot
in the block draw uniformly from the digits different from its predecessor.
Make these walks independent over primes and blocks. Every marginal is
uniform, also at $p=2$. Within a block successive slots differ at every
prime. On the large primes this holds because their integer labels differ
by one. Slots with any one fixed label occupy different blocks. For a
fixed small target their survival events are therefore independent, and
\eqref{eq:mean} still gives $\E U\ge r+B+2S\eps$.

Changing the walks on a block of $h$ slots changes $U$ by at most $h$.
The bounded differences inequality gives
\begin{equation}\label{eq:walk}
 \Prb(U<r+B)\le
 \exp\!\left(-\frac{2(S\eps)^2}{\sum_{\rm blocks}h^2}\right)
 \le \exp(-cS\eps^3/L).
\end{equation}
Indeed, revealing the independent blocks in turn gives conditional
expectation differences of mean zero and range of length at most $h$.
Their conditional exponential moments at $\lambda$ are at most
$\exp(\lambda^2h^2/8)$. Multiplication and optimization give the first
bound, and $\sum h^2\le bk\ll SL/\eps$ gives the second.
Since $S\ge t$ and $z=o(t\eps^3/L)$, all small targets
again satisfy the required bound with probability tending to one.

We can also take the slots to represent distinct vertices. Distinct labels
already differ in the large coordinates. Repeated labels require $k>A$,
which implies $\kappa_s\gg1/\eps$. For any integer $M\ge1$,
\[
 M/\varphi(M)\ll 1+\log\log(3M).
\]
To see this, apply Mertens' estimate up to $(\log(3M))^2$. The sum
of reciprocals of the remaining prime factors is bounded using
$\omega(M)\le\log M/\log 2$. If $R\le t^{10}$, this would give
$\kappa_s=O(\log L)=o(1/\eps)$. Thus $R>t^{10}$ when labels repeat.
Two slots of the same label have independent uniform small vectors,
and the probability that any such pair coincides is at most
$k^2/R=o(1)$, since $k=O(tL^{10})$. Fix an outcome giving both
distinctness and domination, and choose one lift per slot.

The blocks now form disjoint paths, with one-vertex paths allowed.
Call two vertices compatible if $n$ is odd or they have the same
parity. A compatible pair has at least
$\prod_{p\mid n,\ p>2}(p-2)$ common neighbours, by choosing one
allowed digit at each prime and then a lift. At $2$ the common digit
must have the opposite parity. The displayed product is at least
$(t-2)!$ for large $t$, as one sees by ordering the odd primes.
The same bound holds for the number of neighbours of one vertex.
Join the paths in cyclic order, forbidding every original vertex
and every connector already used. For compatible endpoints use one
fresh common neighbour. For opposite parities first take a fresh
neighbour of the first endpoint and then a fresh common neighbour
of that vertex and the second endpoint. The forbidden list has size
$O(k)$, much smaller than $(t-2)!$. There are at least two blocks
since $k\ge t>b$. This constructs a simple cycle of length
$k+O(\eps k+1)$ containing all the slots. In view of \eqref{eq:lower}
and $m_r(n)\le c_r(n)$ it proves \eqref{eq:multiple} throughout the
present range. In particular $c_1(P(y))\sim e^{\gamma_{\rm E}}y$,
so \eqref{eq:fgkmt} gives $g(P(y))/c_1(P(y))\to\infty$ as well.

\section{Large multiplicities}\label{sec:dense}

It remains to prove \eqref{eq:multiple} for $tL^9<r\le\varphi(n)$.
Counting ordered incidences between a proposed set and the vertices
it dominates gives
\begin{equation}\label{eq:degree}
 m_r(n)\varphi(n)\ge nr .
\end{equation}
Here $t/r=o(\eps)$ uniformly, so the leading term $r\kappa$ suffices
for both bounds. To handle moduli with very large prime factors, we
first reduce the number of distinct target vectors that must be tested.

\subsection{A cycle with bounded coordinate sizes}
Put $Q=r^2$. For each $p\mid n$ with $p\le Q$, retain all $d_p=p$
digits. For each $p>Q$ choose a different unused prime
$d_p\in[Q/2,Q]$ and retain the digits $0,\ldots,d_p-1$. There are
enough unused primes by the prime number theorem, since
$Q/(t\log Q)\to\infty$ uniformly in this range. The retained vertex set $V'$ contains all lifts of
these vectors. Its size $N'$ and the fraction $\rho$ adjacent to
each retained target are
\begin{equation}\label{eq:retained}
 N'=\frac{n}{\rad(n)}\prod_{p\mid n}d_p,\qquad
 \rho=\prod_{p\mid n}(1-1/d_p)=\frac{1+O(t/Q)}{\kappa}.
\end{equation}
Only the replaced coordinates contribute to the error in the product.
If a target has a digit outside the retained range, replace that digit
by any retained digit. Every neighbour of the resulting target in $V'$
is also a neighbour of the original one. Thus at most $Q^t$ target
vectors suffice. We have $N'\rho\ge r$. With no replacement this is
$\varphi(n)\ge r$. With a replacement we have $N'\ge Q/2$ and
$\kappa\ll L$ by \eqref{eq:small} applied at $r=1$.

There is a simple cycle through $V'$. List the vectors
$(j\bmod d_p)_{p\mid n}$ for $0\le j<\prod d_p$. The $d_p$ are
pairwise coprime, so each vector occurs once. Successive vectors,
including the last and the first, differ at every coordinate. Repeat
the list $n/\rad(n)$ times, taking a different lift of each vector on
each pass. This lists each retained vertex exactly once on a cycle.

\subsection{Sampling paths and joining them}
Set $p_0=(1+4\eps)r/(N'\rho)$. If $p_0>1-\eps$, the whole cycle
has at most $(1+O(\eps))r\kappa$ vertices and gives the required
multiplicity. Otherwise break the cycle into paths of $b=\lceil L^4\rceil$
vertices each, with a possible shorter last path. Select each path
independently with probability $p_0$.

For a fixed retained target, the number of its neighbours on selected paths is
a sum of independent Bernoulli variables with weights in $[0,b]$ and
mean $(1+4\eps)r$. The selected size has the same form and mean
$p_0N'\ge r$. The probability of fewer than $r$ neighbours or of a
total size above $(1+\eps)p_0N'$ is $O(\exp(-c\eps^2r/b))$, for each
fixed target. Here we use the usual multiplicative Chernoff estimates
for sums with weights at most $b$. Dividing by $b$ reduces the summands
to $[0,1]$, where $e^{\lambda u}\le1+u(e^\lambda-1)$ gives the
exponential moment bound for either tail.

We also need common neighbours outside the selected paths. Any compatible
pair in $V'$ has at least $cN'\rho^2$ common neighbours in $V'$ for
an absolute $c>0$. In an odd coordinate with $d_p=d$, at least $d-2$
digits are available, and
\[
 \frac{1-2/d}{(1-1/d)^2}=1-\frac1{(d-1)^2}.
\]
The product of these ratios over all odd primes is positive, and the
$d_p$ are distinct. In a binary coordinate a compatible pair leaves
one digit out of two. Identical endpoints are included, which also
bounds the supply of neighbours of a single vertex. For each such pair
the common neighbours on unselected paths have mean at least
$c(1-p_0)N'\rho^2$. The same weighted tail estimate bounds the
probability of having fewer than half their mean by
$\exp(-c'(1-p_0)N'\rho^2/b)$.

Both exponents $\eps^2r/b$ and $(1-p_0)N'\rho^2/b$ exceed
$t\log Q$ by factors tending uniformly to infinity. For the second
use $1-p_0\ge\eps$, $N'\ge r$ and $\rho\gg1/L$, giving a lower bound
$\gg\eps r/L^6$. The comparisons hold at $r=tL^9$ and $r/\log r$
increases thereafter. The union bound over at most $Q^t$ targets and
$Q^{2t}$ ordered pairs gives a selection with all the stated properties.

At most $1+(1+\eps)p_0N'/b$ paths have been selected, since at most
one can be short. At least two are selected because each target has
$r>b$ neighbours among them. Every compatible pair has
$\gg\eps N'/L^2$ common neighbours outside the selected paths.
This exceeds $2(1+2N'/b)$ for large $t$. Join the paths in cyclic
order by the procedure of Section~\ref{sec:cycle}, choosing all
connectors outside the selected paths and avoiding earlier connectors.
The lower bound on individual neighbours covers the first choice
at opposite parities. The resulting simple cycle contains at least
$r$ neighbours of every target. Its length is at most
\[
 (1+\eps)p_0N'+O(1+p_0N'/b)=(1+O(\eps))r\kappa .
\]
Together with \eqref{eq:degree} this completes the proof of
Theorem~\ref{thm:uniform}.

\end{document}